\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Extremal sets for rainbow sum-free colorings with four to seven colors},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{Extremal sets for rainbow sum-free colorings with four to seven colors}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
The rainbow Erd\H{o}s--Rothschild problem for Schur triples asks which
subsets of $[n]=\{1,\ldots,n\}$ admit the most $r$-colorings in which no
solution to $x+y=z$ has three distinct colors. We determine the unique
maximizer for $4\le r\le7$ and all sufficiently large $n$. For $n=2N$
it is $[N-1,n]$, with $g(n,r)=r^N(3-2/r)^2$. For $n=2N+1$ and
$5\le r\le7$ it is $[N,n]$, with $g(n,r)=r^{N+1}(3-2/r)$.
For odd $n$ and $r=4$ it is $[n]$, with maximum $g([n],4)$, the
number of admissible four-colorings of the full interval.
This proves the sufficiently-large-$n$ form of a conjecture of
Cheng, Jing, Li, Wang and Zhou. Their stability theorem reduces the
problem to a few configurations. Near the upper interval, two
matchings of Schur constraints form paths. A path counting bound
gives geometric decay and reduces the sharp comparison and its
equality cases to exact finite enumeration.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction}\label{sec:intro}

Rainbow Erd\H{o}s--Rothschild problems maximize the number of colorings
that avoid a prescribed rainbow configuration, extending the classical
monochromatic Erd\H{o}s--Rothschild line on graphs and integers
\cite{abks2004,bls2016,psy2017,ht2017,lss2021} as well as earlier work
on rainbow solutions to linear equations \cite{fmr2008}. Hoppen, Lefmann and
Odermann~\cite{hoppen2015,hoppen2017} studied this question for edge-colorings of
graphs. In arithmetic settings it has been studied for Schur
triples~\cite{cheng2023} and for arithmetic progressions~\cite{lin2022}.
For Schur triples, choosing a sum-free domain gives complete freedom to
color its vertices. Enlarging the domain adds vertices to color but
also imposes constraints. The extremal question is which domains
benefit most from that trade-off.

Write $[a,b]=\{a,a+1,\ldots,b\}$ for an integer interval and $[n]=[1,n]$.
An $r$-coloring of $A\subseteq[n]$ is a map from $A$ to $[r]$.
It is \emph{rainbow sum-free} if no Schur triple $x+y=z$ in $A$
has three distinct colors. We use only \emph{restricted} Schur triples,
those satisfying $x<y<z$, since a repeated summand repeats a color.
Let $g(A,r)$ count the rainbow sum-free $r$-colorings of $A$, and put
$g(n,r)=\max_{A\subseteq[n]}g(A,r)$.
Throughout, write $n=2N+p$ with $p\in\{0,1\}$ and let $M=N+p$.

\begin{theorem}\label{thm:main}
There exists $n_0$ such that for every $n\ge n_0$ and every
$r\in\{4,5,6,7\}$ the following table gives $g(n,r)$ and its unique
maximizing set.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Parameters & $g(n,r)$ & Unique maximizing set \\
\midrule
$n=2N$ & $r^M(3-2/r)^2$ & $[N-1,n]$ \\
$n=2N+1,\ r=4$ & $g([n],4)$ & $[n]$ \\
$n=2N+1,\ 5\le r\le7$ & $r^M(3-2/r)$ & $[N,n]$ \\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

Cheng, Jing, Li, Wang and Zhou~\cite{cheng2023} determined the unique
maximizers for sufficiently large $n$ when $r=3$ and when $r\ge8$.
Their Conjecture~6.1 proposed the sets and values in
Theorem~\ref{thm:main} for the remaining color range.
Theorem~\ref{thm:main} establishes all three parts for sufficiently
large $n$. Section~\ref{sec:comparison} also gives a counterexample
at $n=14$ to the printed even-$n$ statement.

We use the stability theorem of Cheng et al.\ (their Theorem~1.8)
to localize maximizers, and their dense-set counting theorem
(Theorem~1.5) to handle sets close to $[n]$ when $r=4$.
The remaining sharp comparison is near the upper half of $[n]$.
The upper-interval argument in \cite[Section~5]{cheng2023} uses a
single matching to constrain colorings. Its multiplier
$(3r-2)^2/r^3$ per additional element in the relevant estimate
is greater than one for $4\le r\le7$.
Our bound uses the two smallest elements to define two matchings
whose union consists of paths. A matrix norm bounds the number of
colorings along each path. The resulting estimate limits both the
size excess and the number of holes to a finite range, where exact
counting distinguishes the maximizing intervals from all other
configurations.

\section{Candidate counts and localization}\label{sec:local}

Fixing the color at one vertex of a restricted Schur triple leaves
$3r-2$ ordered pairs of colors at the other two vertices. The pairs
either have equal colors, or have one entry equal to the fixed
color and the other different. For even $n=2N\ge14$, the only
restricted Schur triples in $[N-1,n]$ are
$(N-1,N,2N-1)$ and $(N-1,N+1,2N)$. Indeed, two distinct summands
both at least $N$ would have sum at least $2N+1$, and the allowable
partners of $N-1$ are $N$ and $N+1$. After fixing the color of
$N-1$, the two constraints use disjoint pairs. Thus
$g([N-1,n],r)=r^{M-2}(3r-2)^2$.
For odd $n=2N+1\ge15$, the only restricted Schur triple in
$[N,n]$ is $(N,N+1,2N+1)$, which gives
$g([N,n],r)=r^{M-1}(3r-2)$.
In the odd four-color case $[n]$ admits $4+6(2^n-2)=6\cdot2^n-8$
colorings using at most two colors, all rainbow sum-free.
Here $4^M=2^{n+1}$, so this lower bound exceeds
$(29/10)4^M$ for odd $n\ge15$.

Define
\begin{equation}\label{eq:target}
T_{r,0}=(3-2/r)^2,\qquad
T_{4,1}=29/10,\qquad T_{r,1}=3-2/r\quad(5\le r\le7).
\end{equation}
Every maximizing $A$ satisfies $g(A,r)\ge T_{r,p}r^M$.
Since $T_{r,p}>r^{1-p}$ and $g(A,r)\le r^{|A|}$, its excess
$c=|A|-M$ satisfies
\begin{equation}\label{eq:excess}
c\ge2-p.
\end{equation}

Put $\varepsilon=1/1000$, let $O$ be the odd elements of $[n]$,
and let $I_0=[N+1,n]$. Theorem~1.8 of \cite{cheng2023}
states that for fixed $r\ge4$ and $\varepsilon>0$ there is
$\delta>0$ such that, for all sufficiently large $n$,
$g(A,r)\ge r^{n/2-\delta n}$ implies
$|A\triangle O|\le\varepsilon n$ or
$|A\triangle I_0|\le\varepsilon n$, with a third possibility
$|A\triangle[n]|\le\varepsilon n$ when $r=4$. Our lower
bound exceeds $r^M$, so the theorem applies to every maximizer.

In the third possibility, $|A|\ge(1-\varepsilon)n\ge(1-4^{-3})n$.
By the dense-set bound in \cite[Theorem~1.5]{cheng2023}, for
all sufficiently large $n$ we have
\begin{equation}\label{eq:dense}
g(A,4)\le 6\cdot2^{|A|}+\eta_n2^n,\qquad
\eta_n=2^{-n/(26\log_2 n)}.
\end{equation}
For even $n$ this is at most $(6+\eta_n)2^n$, strictly less
than $(25/4)2^n=T_{4,0}4^M$ for sufficiently large $n$.
For odd $n$, any proper subset in this neighborhood has
$|A|\le n-1$, so the bound is at most $(3+\eta_n)2^n$.
For sufficiently large $n$ this is strictly less than
$6\cdot2^n-8$, the lower bound for $g([n],4)$.

For either of the other two neighborhoods, $|A|\le M+\varepsilon n$.
Suppose $t\in A$ and $k$ disjoint pairs in $A\setminus\{t\}$ form
restricted Schur triples with $t$. Conditioning on the color of
$t$, each pair is subject to the $3r-2$ bound, so
\begin{equation}\label{eq:matching}
g(A,r)\le r^{|A|}\alpha_r^k,\qquad
\alpha_r=(3r-2)/r^2\le5/8 \quad (4\le r\le7).
\end{equation}
We use this bound in two situations, following the matching
constructions in \cite[Lemmas~5.2 and~5.3]{cheng2023}.

\begin{itemize}
\item Suppose $|A\triangle O|\le\varepsilon n$. Since \eqref{eq:excess}
gives $|A|>M=|O|$, choose an even $t\in A$.
If $t\ge n/3$, the pairs $\{x,t-x\}$ with $x$ odd and
$1\le x<t/2$ are disjoint in $O$ and number at least
$t/4-1\ge n/12-1$.
If $t<n/3$, the pairs $\{x,x+t\}$ for odd $x\le n-t$ give
at least $(n-t)/2$ edges in $O$. Each component is a path of
step $t$, so taking alternate edges gives a matching of size
at least $(n-t)/4\ge n/12$.
\item Suppose $|A\triangle I_0|\le\varepsilon n$ and
$t=\min A\le n/3$. In this case $t\notin I_0$ and the pairs
$\{x,x+t\}$ in $I_0$ give $M-t\ge n/6$ edges. These also
form paths of step $t$ and have a matching with at least $n/12$ edges.
\end{itemize}

In either situation at most $\varepsilon n$ matching edges are
lost on restricting to $A$. For $n\ge14$ this leaves
$k\ge n/12-1-\varepsilon n\ge5\varepsilon n$. Consequently
\[
g(A,r)/r^M\le \bigl(7(5/8)^5\bigr)^{\varepsilon n}<1,
\]
which rules out these situations for a maximizer.
Thus, apart from the full interval in the odd four-color case,
it suffices to consider sets with $\min A>n/3$.

\section{A bound from two matchings}\label{sec:paths}

For real $x$, write $x_+=\max(0,x)$.

\begin{lemma}\label{lem:paths}
Let $A\subseteq[n]$ have at least two elements and let
$m=\min A>n/3$. Set $c=|A|-M$, $h=|[m,n]\setminus A|$ and
\begin{equation}\label{eq:edges}
E(c,h,p)=(2c+h+p-3)_++(2c+p-4)_+.
\end{equation}
Then for $4\le r\le7$,
\begin{equation}\label{eq:bound}
g(A,r)/r^M\le F_{r,p}(c,h):=r^c q_r^{E(c,h,p)},
\end{equation}
where $(q_4,q_5,q_6,q_7)=(171/250,3/5,11/20,1/2)$.
For $c\ge2$, $F_{r,p}(c,0)$ decreases by the factor $rq_r^4<1$
as $c$ increases by one. For each fixed $c$, $F_{r,p}(c,h)$
is nonincreasing in $h$ and tends to zero as $h\to\infty$.
\end{lemma}

\begin{proof}
Let $b$ be the second smallest element of $A$ and let $d=b-m-1$.
Exactly $d$ of the $h$ holes are below $b$, and
$m=n+1-|A|-h=N+1-c-h$. For each $a\in\{m,b\}$ take the
edges $\{x,x+a\}$ with $x>b$ and both endpoints in $A$.
The lower endpoints are at most $n-m<2m$ and the upper
endpoints exceed $2m$. For each $a$ the edges form a matching.
Before deleting the $h-d$ holes above $b$, the matchings have
$(n-m-b)_+$ and $(n-2b)_+$ edges, respectively.
Each hole removes at most one edge from each matching. The first
lower bound is therefore
\[
(n-m-b-(h-d))_+=(2c+h+p-3)_+,
\]
and the second is
\[
(n-2b-(h-d))_+=(2c+h+p-d-4)_+\ge(2c+p-4)_+.
\]
Hence the union has at least $E(c,h,p)$ edges.

The matchings have distinct edge lengths and their union has
maximum degree two. Any cycle would alternate between the
two matchings. Traversing it from a lower endpoint, each
two-edge step from lower endpoint to lower endpoint would
change the position by $m-b$ if it starts with a shift-$m$
edge, or by $b-m$ if it starts with a shift-$b$ edge.
The starting edge type is the same at every such step on
the cycle, and a fixed nonzero increment cannot return to
the initial position. Thus all components are paths, including
isolated vertices on the vertex set $A\setminus\{m,b\}$.

Condition on the colors of $m$ and $b$. For an edge corresponding
to a fixed color $j$, let $B_j$ be the $r\times r$ matrix whose
$(u,v)$ entry is one when $u=v$ or $j\in\{u,v\}$, and zero
otherwise. This is the identity plus the adjacency matrix of
the star with center $j$. The star acts on the span of the
center vector and the normalized sum of the other coordinate
vectors as the matrix with zero diagonal and both off-diagonal
entries $\sqrt{r-1}$. It vanishes on the orthogonal complement.
It follows that $\|B_j\|_2=1+\sqrt{r-1}$. For a path of $\ell$
edges of respective types $j_1,\ldots,j_\ell$, the number of
allowed colorings along the path is at most
\[
\mathbf{1}^{\mathsf T}B_{j_1}\cdots B_{j_\ell}\mathbf{1}
\le r(1+\sqrt{r-1})^\ell,
\]
where $\mathbf{1}$ is the length-$r$ all-ones vector.
This counts the constraints in the two matchings. Any further
Schur constraints can only reduce the count.
If the union has $e$ edges, multiplying the path bounds and
summing over the $r^2$ colors of the two fixed vertices gives
\[
g(A,r)\le r^{|A|}\bigl((1+\sqrt{r-1})/r\bigr)^e.
\]
For the four stated rational numbers, $rq_r-1\ge0$,
$(rq_r-1)^2\ge r-1$, $q_r<1$, and $rq_r^4<1$ by direct
substitution. With $e\ge E(c,h,p)$ this proves \eqref{eq:bound}.
At $h=0$ and $c\ge2$, both arguments of the positive parts in
\eqref{eq:edges} are nonnegative, and their sum increases by four
when $c$ increases by one. The first positive part is nondecreasing
and unbounded as $h$ increases, which proves the last claim.
\end{proof}

\section{Exact comparison on a finite domain}\label{sec:comparison}

For each $(r,p)$ we retain only pairs $(c,h)$ with $c\ge2-p$,
$h\ge0$ and $F_{r,p}(c,h)\ge T_{r,p}$. These are exhaustive
for a maximizer with $\min A>n/3$ by \eqref{eq:excess} and
Lemma~\ref{lem:paths}. Search $c=2-p,3-p,\ldots$ and stop
when $c\ge2$ and $F_{r,p}(c,0)<T_{r,p}$. For each visited
$c$, search $h=0,1,\ldots$, stopping at the first strict
failure of the inequality. The decay in Lemma~\ref{lem:paths}
ensures termination and excludes every later pair. In particular
we visit $c=1$ in odd parity independently of the stopping
test for $c\ge2$.

\subsection{Reduction to two windows}\label{sec:windows}

Put $L=n-2m=2(c+h-1)+p$. Any restricted Schur triple has
summands $m+i,m+j$ with $0\le i<j\le L$ and sum $2m+s$
with $s=i+j\in[1,L]$. Since $L<m$, the windows
$[m,m+L]$ and $[2m+1,2m+L]$ are disjoint, and the upper
window contains only sums. Every vertex outside the two
windows is free. Use the window offsets
$U=\{0,\ldots,L\}$ and $V=\{1,\ldots,L\}$ with distinct
labels for the two windows. Offset $0$ in $U$ is present.
For a given $h$ we consider every way to delete at most $h$
other offsets, since the remaining holes may be outside the
windows. This includes the pattern of every eligible $A$.
If there are $v$ retained offsets and $C$ valid colorings of them,
then
\begin{equation}\label{eq:ratio}
g(A,r)/r^M=C\,r^c/r^v.
\end{equation}

\subsection{Integer enumeration}\label{sec:algorithm}

For each retained lower-window coloring $f$, let
$P_s=[r]$ at each retained upper offset $s$. For every retained
pair $i<j$ with $i+j=s$, intersect $P_s$ with $\{f(i),f(j)\}$ if
the two colors differ. This accounts for every constraint on
$s$. The number of extensions is $\prod_s|P_s|$, since the
upper offsets are subject to separate constraints once $f$ is fixed.
In the recursion below we label the $k$ colors already used
as $1,\ldots,k$. All unused colors give the same number of
extensions by relabeling. Thus a single new-color branch can
represent all $r-k$ possible choices, with their multiplicity.

The certificate computes all counts
deterministically from the specified integer triples and palettes.
The separate verifier generates triples on actual subsets of an integer
interval and propagates color restrictions in order of vertex degree.
It cross-checks the counts, including the two values at $n=14$.

The following pseudocode gives the outer enumeration and the
recursive count. Palettes in a recursive call are local to that branch.
\begingroup
\small
\begin{verbatim}
for r in 4,...,7 and p in 0,1:
    for c = 2-p, 3-p, ...:
        if c >= 2 and F(r,p,c,0) < T(r,p): break
        for h = 0, 1, ... while F(r,p,c,h) >= T(r,p):
            L := 2*(c+h-1) + p
            for each deletion set of size at most h
                  among the 2*L removable offsets:
                U, V := retained lower and upper offsets
                C := Count(empty prefix, full palettes on V)
                record C*r^c / r^(|U|+|V|) and the deletion set

Count(f, P):
    if f colors all of U: return product over s in V of |P[s]|
    i := least uncolored offset of U
    k := number of different colors in f
    total := 0
    for a = 1,...,min(k+1,r):
        w := 1 if a <= k else r-k
        P' := copy of P
        for j in the domain of f with i+j in V and f(j) != a:
            P'[i+j] := P'[i+j] intersect {f(j), a}
        if no palette in P' is empty:
            total := total + w * Count(f extended by i -> a, P')
    return total
\end{verbatim}
\endgroup

The comparisons use integers for all coloring counts and rational
arithmetic for \eqref{eq:bound} and \eqref{eq:ratio}.
Table~\ref{tab:maxima} gives the exact results of the
38 parameter cases and 154 deletion patterns.
The equality column lists the cases attaining $T_{r,p}$, and
all seven have an empty deletion set. The odd four-color
row has maximum $83/32<29/10$.

\begin{table}[htbp]
\centering
\caption{Maximum normalized counts over the retained window patterns.}
\label{tab:maxima}
\begin{tabular}{@{}ccrrrr@{}}
\toprule
$r$ & $p$ & Pairs $(c,h)$ & Patterns & Maximum & Equality $(c,h)$ \\
\midrule
4 & 0 & 7 & 27 & $25/4$ & $(2,0)$ \\
4 & 1 & 8 & 32 & $83/32$ & --- \\
5 & 0 & 3 & 11 & $169/25$ & $(2,0)$ \\
5 & 1 & 5 & 21 & $13/5$ & $(1,0)$ \\
6 & 0 & 3 & 11 & $64/9$ & $(2,0)$ \\
6 & 1 & 5 & 21 & $8/3$ & $(1,0)$ \\
7 & 0 & 3 & 11 & $361/49$ & $(2,0)$ \\
7 & 1 & 4 & 20 & $19/7$ & $(1,0)$ \\
\bottomrule
\end{tabular}
\end{table}

The supplementary Python certificate uses only the standard library.
It implements this enumeration and the recursion in the remark below.

\subsection{Conclusion of the proof}\label{sec:conclusion}

For even $n$ and for odd $n$ with $5\le r\le7$, each candidate
in Section~\ref{sec:local} attains $T_{r,p}r^M$. Conversely
every maximizer has $\min A>n/3$ and must be an equality case
of Table~\ref{tab:maxima}. Since $h=0$, $A=[m,n]$, and
$m=N+1-c$ gives precisely the stated intervals.
For odd $n$ and $r=4$, the window bound rules out all retained
patterns, while Section~\ref{sec:local} rules out all proper
subsets in the dense case. Hence $[n]$ is the unique maximizer
and the maximum is $g([n],4)$. Taking the maximum of the finitely
many lower thresholds on $n$ proves Theorem~\ref{thm:main}.

\begin{remark}
At $n=14$ and $r=4$, exact enumeration gives
\[
g([14],4)=104896>102400=g([6,14],4).
\]
The second count also follows from the two restricted Schur
triples in the candidate interval. For the first count, generate
all triples $(x,y,x+y)$ with $x<y$ and $x,y,x+y\in[14]$.
Color vertices in increasing order, branching once for each
used color and with weight $4-k$ for the new color if $k<4$
colors have been used. Discard a branch if the current vertex
completes a rainbow triple. At a complete coloring the
contribution is one, and summing branch values with these
weights counts labeled colorings by the same relabeling
argument as in Section~\ref{sec:algorithm}. The supplement
also implements this recursion. Thus the unrestricted even-$n$
quantifier of \cite[Conjecture~6.1(i)]{cheng2023} fails at $n=14$.
\end{remark}

\section*{Data and code availability}
The supplementary archive \texttt{supplement.zip} contains the deterministic enumeration certificate \texttt{certify.py} and reproduction instructions.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}